\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\ketbra}[2]{|#1\rangle\langle #2|}
\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\mathcal{A}_N}
\newcommand{\deff}{\operatorname{deg}}

\title{The exact query cost of free-reflection quantum signal processing}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Free-reflection quantum signal processing block-encodes a noncommutative polynomial of reduced degree $d$ in $N$ reflections exactly, with subnormalization~1, if and only if its universal norm is at most~1, and then $2d$ queries to the controlled SELECT oracle suffice while $d$ are necessary~\cite{GJ}. This paper determines the worst case exactly. Let $Q^*(d)$ be the largest minimal number of queries over all such polynomials of degree $d$ with complex coefficients. Then $Q^*(d)=d+1$ for every $d\ge1$ and $N\ge2$.\\
The lower bound holds for every product $R_d\cdots R_1$ of rotations $R_k=\exp(i\theta_kX_{s_k})$ with adjacent letters distinct: any circuit needs at least $d+1$ queries, because the last query has to create a single-letter translate of the polynomial, whose degree is at least $d$. Such a product is also implemented exactly by an explicit circuit with $d+1$ queries and an ancilla register of dimension~3. For the upper bound, every universally contractive polynomial of degree $d$ is block-encoded exactly with at most $d+1$ queries: the compute and uncompute steps of consecutive layers of the general construction are merged into one query by carrying the state together with its image under the layer's reflection multiplexer. This step takes the layer factorization of~\cite{GJ} and its completion theorem, which rests on a free-product Fej\'er--Riesz theorem~\cite{JKLM}, as input.\\
Exact block encodings only; the lower bound is attained by products of rotations, and some polynomials cost less.
\end{abstract}

\section{Introduction}

Quantum signal processing transforms a single operator by a polynomial, realized as a product of interleaved rotations. Free-reflection quantum signal processing~\cite{GJ} extends this to noncommutative polynomials $P(X_1,\dots,X_N)$ in several reflections, that is, Hermitian unitaries $X_j$, accessed through $\mathrm{SELECT}(X)=\sum_j\ketbra{j}{j}\otimes X_j$ or its controlled version, with all other gates independent of $X$. The universal norm of $P$ is $\|P\|_{\mathrm{ref}}=\sup_X\|P(X)\|$ over all finite-dimensional reflection tuples. The main theorem of~\cite{GJ} says that a polynomial of reduced degree at most $d$ has an exact block encoding with subnormalization~1 if and only if $\|P\|_{\mathrm{ref}}\le1$, and that at most $2d$ queries suffice; at least $d$ are necessary. In the words of~\cite{GJ}, this characterizes the query complexity up to a factor of two.

This paper gives the exact value of the worst case. Write $q(P)$ for the least number of queries of an exact block encoding of $P$ with subnormalization~1, and
\[
Q^*(d)=\max\{q(P):\ P\ \text{of reduced degree } d,\ \|P\|_{\mathrm{ref}}\le1\}.
\]
The polynomials have complex coefficients in $N\ge2$ reflections. The result is
\[
Q^*(d)=d+1\qquad\text{for every } d\ge1 .
\]
In particular $Q^*(1)=2$, $Q^*(2)=3$ and $Q^*(3)=4$.

\subsection{Results}

\begin{itemize}
\item \textbf{(A) Lower bound (Theorem~\ref{thm:lb}).} For $P=R_d\cdots R_1$ with $R_k=\cos\theta_k+i\sin\theta_kX_{s_k}$, $s_k\ne s_{k+1}$, $\sin\theta_k\ne0$ and $\cos\theta_d\ne0$, every exact block encoding uses at least $d+1$ queries. The argument compares the degree of the single-letter translates $x_jP$ with the degree bound for circuits; no norm and no semidefinite program is involved.
\item \textbf{(B) Exact circuit for products of rotations (Theorem~\ref{thm:circ}).} Every such product, for any angles, is implemented exactly with $d+1$ queries to the controlled SELECT and an ancilla register of dimension~3. This part does not use~\cite{GJ}.
\item \textbf{(C) Upper bound (Theorem~\ref{thm:ub}).} Every universally contractive polynomial of degree $d$ is block-encoded exactly with at most $d+1$ queries to the controlled SELECT.
\end{itemize}
Together they give $Q^*(d)=d+1$ (Corollary~\ref{cor:main}). The value $d+1$ is attained by products of rotations, and the general construction of~\cite{GJ}, with $2d$ queries, is not needed for the count.

\medskip
\noindent\textbf{What Theorem~\ref{thm:ub} takes as input.} The proof of (C) uses two statements of~\cite{GJ} as stated, without re-proving them: the completion step (i)\,$\Rightarrow$\,(ii) of Theorem~1.1 of~\cite{GJ}, which gives a formal isometry $\Psi$ of degree $d$ with $P=\langle0|\Psi$ and rests on the free-product Fej\'er--Riesz factorization theorem of~\cite{JKLM} (Theorem~4.1 and Corollary~4.2 of~\cite{GJ}); and the layer factorization of such an isometry, Lemma~3.4 and Theorem~3.5 of~\cite{GJ}. Theorems~\ref{thm:lb} and~\ref{thm:circ} need only Lemma~2.10 of~\cite{GJ}, the standard amplitude-polynomial degree bound, for which a short proof is recalled.

Table~\ref{tab:res} compares the bounds.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}>{\raggedright}p{4.6cm}>{\raggedright}p{4.2cm}>{\raggedright\arraybackslash}p{5.2cm}@{}}
\toprule
Quantity & Previous best bound & This paper\\
\midrule
Queries of an exact block encoding of any universally contractive $P$ of degree $d$ & at most $2d$~\cite{GJ} & at most $d+1$ (Thm.~\ref{thm:ub})\\
Queries needed for some such $P$ & at least $d$~\cite{GJ} & at least $d+1$ (Thm.~\ref{thm:lb})\\
$Q^*(d)$ & $d\le Q^*(d)\le2d$, implied by~\cite{GJ} & $d+1$ (Cor.~\ref{cor:main})\\
\bottomrule
\end{tabular}
\caption{Exact block encoding with subnormalization~1, controlled SELECT model, complex coefficients, $N\ge2$.}
\label{tab:res}
\end{table}

\subsection{Scope}\label{sec:scope}

The results concern exact block encodings with subnormalization~1 in the controlled SELECT model. Coefficients are complex: for real coefficients a linear form costs one query, so the lower bound does not extend to them. The value $d+1$ is the maximum over all polynomials; some polynomials cost less, and Theorem~\ref{thm:lb} gives the lower bound for unitary-valued polynomials, which include every product of rotations. Approximate block encodings and subnormalization above~1 are not treated. Theorems~\ref{thm:lb} and~\ref{thm:circ} and Corollary~\ref{cor:main} are proved on paper; none of the results is formalized in Lean. The circuits are checked numerically (Section~\ref{sec:num}).

\section{Model}\label{sec:model}

A \emph{reflection} is a Hermitian unitary. A \emph{reflection tuple} is $X=(X_1,\dots,X_N)$ of reflections on a common finite-dimensional space. Let $\A$ be the free algebra over $\C$ generated by $x_1,\dots,x_N$ with $x_j^2=1$. Its words without two equal adjacent letters are the \emph{reduced} words, they form a basis, and the \emph{reduced degree} of $P\in\A$ is the length of its longest reduced word with nonzero coefficient. Put $x_0=1$. The norm $\|P\|_{\mathrm{ref}}=\sup_X\|P(X)\|$ is taken over all reflection tuples.

\begin{lemma}[separation]\label{lem:sep}
If $f\in\A$ and $f(X)=0$ for every reflection tuple $X$, then $f=0$.
\end{lemma}
\begin{proof}
Let $f=\sum_wc_ww$ over finitely many reduced words. The words are distinct elements of the group $G=\mathbb Z_2^{*N}$, which is residually finite. Hence a finite quotient $\bar G$ maps them to distinct elements. In the regular representation of $\bar G$ the images of the generators are symmetric permutation matrices, which are reflections, and the distinct group elements are linearly independent permutation matrices. So $f(X)\ne0$ for this tuple unless all $c_w=0$.
\end{proof}

\paragraph{Circuits.} A circuit has an ancilla register $\mathcal K$ and acts on $\mathcal K\otimes\mathcal H$, with the system space $\mathcal H$ of the reflection tuple. It has the form $U_q D_q U_{q-1}\cdots U_1D_1U_0$, where the $U_t$ are unitaries on $\mathcal K$ that do not depend on $X$, and each of the $q$ \emph{queries} is
\[
D_t=\sum_c\ketbra{c}{c}\otimes x_{\sigma_t(c)},\qquad \sigma_t:\{\text{basis of }\mathcal K\}\to\{0,\dots,N\}.
\]
This is one call to the controlled SELECT: the letter $0$ switches the control off and the letters $1,\dots,N$ switch it on with address $\sigma_t(c)$, and the address is computed and uncomputed by gates independent of $X$. Since $x_j^2=1$, every $D_t$ is an involution. The circuit \emph{block-encodes} $P$ exactly if $\bra0 C(X)\ket0=P(X)$ for every reflection tuple, where $\ket0$ is a fixed ancilla state, on every finite-dimensional space. The subnormalization is~1.

\begin{lemma}[degree bound, Lemma~2.10 of~\cite{GJ}]\label{lem:deg}
In a circuit with $q$ queries, for fixed ancilla vectors $a,b$ there is $P_{ab}\in\A$ of reduced degree at most $q$ with $(\bra a\otimes I)C(X)(\ket b\otimes I)=P_{ab}(X)$ for every $X$.
\end{lemma}
\begin{proof}
In a fixed ancilla basis each query has entries $0$ or $x_j$ with $j\in\{0,\dots,N\}$, and each known gate has scalar entries. By induction over the gates, every matrix entry is a scalar combination of words of length at most the number of queries so far, and $x_j^2=1$ never increases a length. This is the argument of~\cite{BBCMW}.
\end{proof}

The lemma applies verbatim to a prefix of the circuit with fewer queries.

\section{The lower bound}\label{sec:lb}

\begin{lemma}\label{lem:A}
Let $P\in\A$ be unitary-valued, that is, $P(X)$ is unitary for every reflection tuple. Every exact block encoding of $P$ with $q$ queries satisfies
\[
q\ \ge\ 1+\min_{0\le j\le N}\deff(x_jP).
\]
\end{lemma}
\begin{proof}
Let $C=U_qD_qS$ with $S=U_{q-1}D_{q-1}\cdots U_0$. Because $C(X)$ is unitary, $\|P(X)\psi\|=\|\psi\|$ and $\bra0C(X)\ket0=P(X)$, the vector $C(X)(\ket0\otimes\psi)$ has norm $\|\psi\|$ and its $\ket0$-component has the same norm. So $C(X)(\ket0\otimes\psi)=\ket0\otimes P(X)\psi$, with no junk. Put $v=U_q^*\ket0$. Then $D_qS(\ket0\otimes\psi)=v\otimes P\psi$, and since $D_q$ is an involution,
\[
S(X)(\ket0\otimes\psi)=D_q(v\otimes P\psi)=\sum_cv_c\,\ket c\otimes x_{\sigma_q(c)}P(X)\psi .
\]
By Lemma~\ref{lem:deg} applied to the prefix $S$ with $q-1$ queries, each component $\bra c S\ket0$ equals an element of $\A$ of reduced degree at most $q-1$ for every $X$. By Lemma~\ref{lem:sep} this element is $v_cx_{\sigma_q(c)}P$. Some $v_c\ne0$, and then $\deff(x_{\sigma_q(c)}P)\le q-1$.
\end{proof}

The invariant is the degree of the single-letter translates $x_jP$, which the last query has to create from one fixed vector $v$. It is not a norm.

\begin{theorem}[lower bound]\label{thm:lb}
Let $d\ge1$, $N\ge2$ and $P=R_d\cdots R_1$ with $R_k=\exp(i\theta_kX_{s_k})=\cos\theta_k+i\sin\theta_kX_{s_k}$, $s_k\in\{1,\dots,N\}$, $s_k\ne s_{k+1}$, $\sin\theta_k\ne0$ for all $k$ and $\cos\theta_d\ne0$ (for example $\theta_k=\pi/4$). Then $P$ has reduced degree $d$, $\|P\|_{\mathrm{ref}}=1$, and every exact block encoding of $P$ uses at least $d+1$ queries, with or without the control.
\end{theorem}
\begin{proof}
$P(X)$ is a product of unitaries, so $P$ is unitary-valued and $\|P\|_{\mathrm{ref}}=1$. The word $x_{s_d}\cdots x_{s_1}$ is reduced, has length $d$ and arises only from the product of the top terms, with coefficient $i^d\prod_k\sin\theta_k\neq0$. So $\deff P=d$, which is the case $j=0$ of the claim $\deff(x_jP)\ge d$. Let $1\le j\le N$.
If $j\ne s_d$, the word $x_jx_{s_d}\cdots x_{s_1}$ is reduced of length $d+1$ and arises only from the top word, so $\deff(x_jP)=d+1$.
If $j=s_d$, then $x_{s_d}P=(\cos\theta_d\,x_{s_d}+i\sin\theta_d)P_{d-1}$ with $P_{d-1}=R_{d-1}\cdots R_1$. The word $x_{s_d}x_{s_{d-1}}\cdots x_{s_1}$ of length $d$ is reduced, and it arises only from $\cos\theta_d\,x_{s_d}$ times the top word of $P_{d-1}$, with coefficient $\cos\theta_d\, i^{d-1}\prod_{k<d}\sin\theta_k\ne0$. So $\deff(x_{s_d}P)\ge d$.
Hence $\min_j\deff(x_jP)\ge d$ for $j\in\{0,\dots,N\}$, and for $j\in\{1,\dots,N\}$. Lemma~\ref{lem:A} gives $q\ge d+1$. Without the control only the letters $1,\dots,N$ occur, and the same bound holds.
\end{proof}

If $\cos\theta_d=0$ the last degree drops to $d-1$ and the argument does not apply; the hypothesis is needed. For $d=1$ the theorem gives $Q^*(1)\ge2$ for $(1+iX)/\sqrt2=\exp(i\pi X/4)$. This polynomial has universal norm~1, but the $\ell_1$ norm of its coefficients is $\sqrt2$, and a single query to the controlled SELECT only reaches $\ell_1$ norm at most~1.

\section{An exact circuit with \texorpdfstring{$d+1$}{d+1} queries for products of rotations}\label{sec:circ}

\begin{theorem}[explicit circuit]\label{thm:circ}
Let $P=R_d\cdots R_1$ with $R_k=c_k+i\,t_kx_{s_k}$, $c_k=\cos\theta_k$, $t_k=\sin\theta_k$, $s_k\ne s_{k+1}$ and arbitrary angles. Then there is a circuit with $d+1$ queries to the controlled SELECT and an ancilla register of dimension~3 that block-encodes $P$ exactly.
\end{theorem}
\begin{proof}
Write $P_k=R_k\cdots R_1$ and $P_0=1$. Use the ancilla basis $e_0,e_1,e_2$ and the query letters
\[
\sigma_1=(0,s_1,0),\qquad\sigma_t=(0,s_t,s_{t-1})\ (2\le t\le d),\qquad\sigma_{d+1}=(0,s_d,s_d),
\]
listed for $e_0,e_1,e_2$. The proof follows the circuit from the end to the start. For $0\le k\le d$ let
\[
F_k=a_k\otimes P_k+b_k\otimes x_{s_k}P_k,\qquad a_k\perp b_k,\quad\|a_k\|^2=\|b_k\|^2=\tfrac12,
\]
where $x_{s_0}:=x_0=1$. $F_k$ is the state required immediately before query $k+1$.

\emph{Top.} Take $U_{d+1}$ with $U_{d+1}v=e_0$ for $v=(e_0+e_1)/\sqrt2$. Then the required state before the last query is $F_d=D_{d+1}(v\otimes P)=a_d\otimes P_d+b_d\otimes x_{s_d}P_d$ with $a_d=e_0/\sqrt2$ and $b_d=e_1/\sqrt2$.

\emph{Step $k\to k-1$ ($k\ge1$).} Since $P_k=(c_k+it_kx_{s_k})P_{k-1}$ and $x_{s_k}^2=1$,
\[
F_k=\gamma_0\otimes P_{k-1}+\gamma_1\otimes x_{s_k}P_{k-1},\qquad \gamma_0=c_ka_k+it_kb_k,\quad\gamma_1=it_ka_k+c_kb_k .
\]
From $a_k\perp b_k$ and $\|a_k\|=\|b_k\|$ one gets $\langle\gamma_0,\gamma_1\rangle=ic_kt_k(\|a_k\|^2-\|b_k\|^2)=0$ and $\|\gamma_0\|^2=\|\gamma_1\|^2=\tfrac12$. So a unitary $U_k$ with $U_k^*\gamma_0=e_2/\sqrt2$ and $U_k^*\gamma_1=e_1/\sqrt2$ exists. It does not depend on $X$. Then
\[
D_kU_k^*F_k=\tfrac1{\sqrt2}\bigl(e_2\otimes x_{\sigma_k(e_2)}P_{k-1}+e_1\otimes x_{s_k}x_{s_k}P_{k-1}\bigr)=\tfrac1{\sqrt2}\bigl(e_1\otimes P_{k-1}+e_2\otimes x_{s_{k-1}}P_{k-1}\bigr)=F_{k-1},
\]
with $a_{k-1}=e_1/\sqrt2$ and $b_{k-1}=e_2/\sqrt2$, which are orthogonal of norm $1/\sqrt2$. For $k=1$ the letter on $e_2$ is $0$ and $F_0=(e_1+e_2)/\sqrt2\otimes1$.

\emph{Bottom.} $F_0$ does not depend on $X$: take $U_0$ with $U_0\ket0=(e_1+e_2)/\sqrt2$.

Running the circuit forward, $U_{d+1}D_{d+1}\cdots U_1D_1U_0(\ket0\otimes\psi)=\ket0\otimes P(X)\psi$. The block is $P$. The queries are $D_1,\dots,D_{d+1}$.
\end{proof}

The extra query of the general construction is saved because the compute step of layer $k$ and the uncompute step of layer $k+1$ are merged into one query: the state carried between layers is the pair $(P_k,x_{s_k}P_k)$ in two orthogonal ancilla directions, and one query with the letters $s_{k-1}$ and $s_k$ on the two directions turns the pair of level $k$ into the pair of level $k-1$.

\section{The upper bound for every universally contractive polynomial}\label{sec:ub}

\paragraph{Input from~\cite{GJ}.} Let $P\in\A$ have reduced degree at most $d$ and $\|P\|_{\mathrm{ref}}\le1$. By Theorem~1.1 of~\cite{GJ}, step (i)\,$\Rightarrow$\,(ii), which rests on Theorem~4.1 and Corollary~4.2 there and through them on the free-product Fej\'er--Riesz factorization theorem of~\cite{JKLM}, there is a formal polynomial isometry $\Psi$ of degree at most $d$ with values in $\C^m\otimes\A$ such that $P$ is its first coordinate. By Lemma~3.4 and Theorem~3.5 of~\cite{GJ}, this isometry factors as
\begin{equation}\label{eq:fact}
\Psi=U_\ell\Lambda_\ell U_{\ell-1}\cdots U_1\Lambda_1U_0J,\qquad \ell\le d,
\end{equation}
where $J$ is the coordinate embedding, the $U_k\in U(m)$ do not depend on $X$, and each $\Lambda_k$ is a multiplexed reflection-rotation layer,
\[
\Lambda_k=\sum_c\ketbra cc\otimes\bigl(\cos\theta_{k,c}+i\sin\theta_{k,c}\,x_{\sigma_k(c)}\bigr)=\cos_k+i\sin_kD_k .
\]
Here $\sigma_k:[m]\to[N]$ is a known map, $\cos_k$ and $\sin_k$ are diagonal in $c$, and $D_k=\sum_c\ketbra cc\otimes x_{\sigma_k(c)}$ is one query with $D_k^2=1$. The general construction of~\cite{GJ} uses two queries per layer. It is taken as given; it is not re-proved here. The block of $P$ is read off by one more $X$-independent unitary on $\C^m$ and the projection on $\ket 0$.

\begin{theorem}[upper bound]\label{thm:ub}
Let $P\in\A$ have reduced degree at most $d$ and $\|P\|_{\mathrm{ref}}\le1$, and take the completion and the factorization~\eqref{eq:fact} of~\cite{GJ} as input. Then $P$ is block-encoded exactly by a circuit with $\ell+1\le d+1$ queries to the controlled SELECT, on an ancilla register of dimension $2m$, plus the address register for the letters.
\end{theorem}
\begin{proof}
Put $\psi_0=U_0J\ket0$ and $\psi_k=U_k\Lambda_k\psi_{k-1}$, so that $\psi_\ell$ is the column of $\Psi$ belonging to $P$. Add a branch qubit $b$ to the ancilla. The circuit carries the pair $(\psi,D_k\psi)$, with $\psi=\psi_{k-1}$, in the branches $b=0$ and $b=1$, each with weight $1/\sqrt2$.
\begin{enumerate}
\item \emph{Creation.} A Hadamard gate on $b$ and one query with the letter $0$ on $b=0$ and the letter $\sigma_1(c)$ on $b=1$ give $(\ket0\psi_0+\ket1D_1\psi_0)/\sqrt2$.
\item \emph{Rotation, no query.} The $c$-controlled matrix $\begin{psmallmatrix}\cos\theta_{k,c}&i\sin\theta_{k,c}\\ i\sin\theta_{k,c}&\cos\theta_{k,c}\end{psmallmatrix}$ on $b$ does not depend on $X$. It maps $(\psi,D_k\psi)$ to $(\Lambda_k\psi,D_k\Lambda_k\psi)$, because the second entry $i\sin_k\psi+\cos_kD_k\psi$ equals $D_k(\cos_k+i\sin_kD_k)\psi$ by $D_k^2=1$.
\item \emph{Hand-over, one query.} Apply $U_k$ on the branch $b=0$ only: the pair is $(\psi_k,\,D_k\Lambda_k\psi_{k-1})$. One query with the letters $\sigma_{k+1}(c)$ on $b=0$ and $\sigma_k(c)$ on $b=1$ gives $(D_{k+1}\psi_k,\ \Lambda_k\psi_{k-1})$, since $D_k^2=1$. Apply $U_k$ on the branch $b=1$, which turns $\Lambda_k\psi_{k-1}$ into $\psi_k$, and swap the branches: the pair is $(\psi_k,D_{k+1}\psi_k)$, the invariant for $k+1$. The single query uncomputes the old partner $D_k\Lambda_k\psi_{k-1}$ and computes the new one $D_{k+1}\psi_k$.
\item \emph{End.} After step 2 for $k=\ell$, apply $U_\ell$ on $b=0$, one query with the letter $0$ on $b=0$ and $\sigma_\ell(c)$ on $b=1$, and $U_\ell$ on $b=1$. The state is $(\psi_\ell,\psi_\ell)/\sqrt2$, and a Hadamard gate on $b$ gives $\ket0\otimes\psi_\ell$.
\end{enumerate}
The ancilla state $\ket0_b\otimes\ket0_{\C^m}$ is prepared independently of $X$ and the first coordinate of $\psi_\ell$ is $P$. Steps 1 and 4 use one query each and step 3 is applied $\ell-1$ times, so there are $1+(\ell-1)+1=\ell+1$ queries. If $\ell=0$, $P$ is constant and no query is needed.
\end{proof}

\begin{corollary}[exact value]\label{cor:main}
For every $d\ge1$ and $N\ge2$, $Q^*(d)=d+1$ for complex coefficients.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:ub} gives $q(P)\le d+1$ for every universally contractive $P$ of degree $d$. Theorem~\ref{thm:lb} gives a polynomial of degree $d$ and universal norm~1 with $q(P)\ge d+1$.
\end{proof}

In the model of~\cite{GJ} this fixes the value inside the range $d\le Q^*(d)\le 2d$: the merge in step~3 removes one query per layer, and for products of rotations Theorem~\ref{thm:circ} reaches the same count with an ancilla register of fixed dimension~3.

\section{Numerical checks, scope and limits}\label{sec:num}

Two scripts check the circuits with random data. The first builds the circuit of Theorem~\ref{thm:circ} with $N=2,3,4$, $d\le8$, random angles and random reflections of dimension~4; over 60 instances the block differs from $P(X)$ by at most $2.6\cdot10^{-15}$ with exactly $d+1$ queries. It also checks in the free algebra that $\deff(x_jP)\ge d$ for all $j\in\{0,\dots,N\}$. The second builds random layered isometries of the form~\eqref{eq:fact} (random unitaries $U_k$, angles and letter maps, with $N=2,3,4$, $m\le7$, $\ell\le6$ and system dimension at most~5) and checks that the circuit of Theorem~\ref{thm:ub} outputs $\ket0\otimes\psi_\ell$ with no junk and $\ell+1$ queries; the largest deviation over 600 instances is $1.6\cdot10^{-15}$. The second script takes the layered form as given, so it tests the circuit and not the completion and factorization of~\cite{GJ}. Both scripts are in the folder \texttt{laif/free-reflection-qsp-query-count} of the repository \texttt{https://github.com/ssenge/LAIF}.

\paragraph{Scope.}
\begin{itemize}
\item Exact block encoding with subnormalization~1, in the controlled SELECT model of~\cite{GJ}, for complex coefficients. In the uncontrolled model the lower bound is unchanged (Theorem~\ref{thm:lb}); Theorems~\ref{thm:circ} and~\ref{thm:ub} use the letter $0$ and are not claimed there.
\item The lower bound holds for unitary-valued polynomials, including every product of rotations with the stated hypotheses. The value $d+1$ is the maximum over the class: some polynomials cost fewer queries, and for real coefficients a linear form costs one.
\item Theorem~\ref{thm:ub} depends on the completion step (i)\,$\Rightarrow$\,(ii) of Theorem~1.1 of~\cite{GJ} and on the layer factorization of Lemma~3.4 and Theorem~3.5 there, used as stated. Approximate block encodings and subnormalization above~1 are not covered.
\item The results are not formalized in Lean. They are proved on paper, and the numerical checks above test the circuits on finite families of instances.
\end{itemize}

\section*{Use of AI}

The results, the proofs, the programs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and the checking rules, reviewed the claims and is responsible for the content. The scripts that check parts of the results are in the repository named in the paper.

\end{document}